\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\usepackage{fancyvrb}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{Hyper-Zeckendorf partitions:\\ conjectures of Ball, Chaiser, Dustin, Edgar and Lagarde}
\author{Yufeng Liu\\ Hokkaido University\\ \texttt{yufengliu2025@gmail.com}}
\date{December 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
Ball, Chaiser, Dustin, Edgar and Lagarde defined the hyper-Zeckendorf partitions of $n$ as the digitwise sums $\ell\odot(n-\ell)$ of two Zeckendorf representations, asked for a formula for their number $hz(n)$, and stated two conjectures about them. We give an explicit description of the set $Hz(n)$: it is exactly the set of digit vectors with entries in $\{0,1,2\}$ and value $n$ in which every $2$ is adjacent only to zeros. We prove both parts of Conjecture 4.3, that the first and last entries of each row of their table agree and that $T(n,\ell)+T(n+1,\ell)=T(n+3,\ell)$; the second identity is the Padovan recursion in $n$, and column $1$ is the Padovan sequence A000931. The proof uses a counting recursion for digit vectors and a window identity for $hz$ at three Fibonacci arguments. Conjecture 4.4 states that the set $S(L)$ of positions $\ell$ with $\ell\odot(n-\ell)=L$ is a disjoint union of dominance intervals. Read literally it holds because one-point sets are dominance intervals; if every interval must have two distinct endpoints it fails at $n=3$. We prove the maximal form: $S(L)$ is the disjoint union of its maximal dominance intervals, there are $2^{e(L)}$ of them and each has $2^{s(L)}$ elements, where $e(L)$ and $s(L)$ count the runs of digits $1$ of $L$ of length at least two and of length one, and the endpoints are given explicitly. All these results are formalized in Lean~4 and checked by the Lean kernel.
\end{abstract}

\section{Introduction}

The Zeckendorf representation of a natural number $n$ is its unique expression $n=\sum_{i\ge1}n_if_i$ with $n_i\in\{0,1\}$ and $n_in_{i+1}=0$ for all $i$, where $f_1=1$, $f_2=2$ and $f_{i+1}=f_i+f_{i-1}$; we also set $f_0=1$. Write $d_i(n)=n_i$, so that $d_i(n)=0$ for all sufficiently large $i$, and put $d_0(n)=0$. Following \cite{bcdel}, the digitwise sum of two representations is the list
\[
n\odot m=(d_1(n)+d_1(m),\,d_2(n)+d_2(m),\,\dots),
\]
and
\[
Hz(n)=\{l\odot(n-l):0\le l\le n\},\qquad hz(n)=|Hz(n)|.
\]
The value of the digit vector $l\odot(n-l)$ is $n$. Row $y$, $y\ge0$, of Figure~8 of \cite{bcdel} lists $hz(n)$ for $f_{y+1}\le n\le f_{y+2}-1$ and has $f_y$ entries; its $\ell$-th entry is
\[
T(y,\ell)=hz(f_{y+1}+\ell-1),\qquad 1\le\ell\le f_y .
\]

A \emph{digit vector} is a finite list $v=(v_1,\dots,v_p)$ with $v_i\in\{0,1,2\}$; its \emph{value} is $\sum_iv_if_i$, and it is \emph{admissible} if $v_i=2$ implies $v_{i-1}=v_{i+1}=0$, where entries outside the list are $0$. Two digit vectors that differ only by trailing zeros are identified; thus the empty vector is the vector of value $0$.

Ball, Chaiser, Dustin, Edgar and Lagarde \cite{bcdel} study these objects in Section~4 of their paper and state the following conjecture.

\begin{quote}
\textbf{Conjecture 4.3 of \cite{bcdel}.} Let $T(n,\ell)$ represent the entry in row $n$ and column $\ell$ of the irregular table given in Figure~8 (where the first row is $0$ and the first column is $1$):

(1) For all $n\ge1$, we have $T(n,1)=T(n,f_n)$.

(2) For all $n$ and $\ell$ with $T(n,\ell)$ defined, we have $T(n,\ell)+T(n+1,\ell)=T(n+3,\ell)$.
\end{quote}

They continue:

\begin{quote}
Any formula for $hz(n)$ would be interesting; part (2) in the conjecture would give a recursion for $hz(n)$ provided we can find the first three defined values in any column. Part (2) of the conjecture also implies that the column 1 is the Padovan sequence (A000931 in [OEIS]).
\end{quote}

Our first result is not a closed formula, but it describes $Hz(n)$, and hence $hz(n)$, explicitly. It is proved in Section~\ref{sec:struct}.

\begin{theorem}\label{thm:struct}
For every $n\ge0$, $Hz(n)$ is the set of admissible digit vectors of value $n$. In particular $hz(n)$ is the number of admissible digit vectors of value $n$.
\end{theorem}

Section~\ref{sec:43} proves the following theorem.

\begin{theorem}\label{thm:43}
Both parts of Conjecture 4.3 hold.
\end{theorem}

Conjecture 4.4 is discussed in Section~\ref{sec:44}. Its literal reading holds because one-point sets are dominance intervals, whereas requiring every interval to have two distinct endpoints makes it false (already at $n=3$). The maximal form, which answers the authors' question about the number of intervals and their endpoints, is Theorem~\ref{thm:blocks}: for every $L\in Hz(n)$ the set $S(L)=\{\ell\in\{0,\dots,n\}:\ell\odot(n-\ell)=L\}$ is the disjoint union of its maximal dominance intervals, there are $2^{e(L)}$ of them, each has $2^{s(L)}$ elements, and their endpoints are given explicitly. Section~\ref{sec:lean} describes the formalization.

\section{The structure of $Hz(n)$}\label{sec:struct}

\begin{proof}[Proof of Theorem~\ref{thm:struct}]
Let $v=l\odot(n-l)\in Hz(n)$. Then $v_i=d_i(l)+d_i(n-l)\in\{0,1,2\}$ and $\sum_iv_if_i=l+(n-l)=n$. If $v_i=2$ then $d_i(l)=d_i(n-l)=1$; since the Zeckendorf representation of $l$ has no two consecutive $1$'s, $d_{i-1}(l)=d_{i+1}(l)=0$, and the same holds for $n-l$; hence $v_{i-1}=v_{i+1}=0$. So $v$ is admissible.

Conversely, let $v$ be admissible of value $n$. Where $v_i=2$ set $a_i=b_i=1$, and where $v_i=0$ set $a_i=b_i=0$. The positions with $v_i=1$ form maximal runs $[p,q]$; in each run put $a_i=1$ at positions $p,p+2,\dots$ and $b_i=1$ at positions $p+1,p+3,\dots$. Every $2$ in $v$ is adjacent only to zeros, so no run of $1$'s touches a position with $a_i=b_i=1$; inside a run the $1$'s of $a$ and of $b$ alternate. Hence neither $a$ nor $b$ has two consecutive $1$'s, and $a_i+b_i=v_i$ for all $i$. Therefore $a$ and $b$ are Zeckendorf representations. Put $l=\sum_ia_if_i$; then $n-l=\sum_ib_if_i$, so by uniqueness of the Zeckendorf representation $d_i(l)=a_i$ and $d_i(n-l)=b_i$, and hence $l\odot(n-l)=v$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:struct} identifies $hz(n)$ with the number of admissible vectors of value $n$. Section~\ref{sec:43} counts these vectors by the position of their last nonzero digit; the recursions obtained there are the ones used in the proof of Conjecture 4.3.
\end{remark}

\section{Counting admissible vectors: Conjecture 4.3}\label{sec:43}

For $p\ge1$ and $n\ge0$ let $E_p(n)$ be the number of admissible vectors $v=(v_1,\dots,v_p)$ of length $p$ and value $n$, and let $B_p(n)$ be the number of them with $v_p\ne2$ (with $E_0(0)=B_0(0)=1$ and $E_0(n)=B_0(n)=0$ for $n\ge1$). A vector of value $n<f_{p+1}$ has $v_i=0$ for $i>p$; if in addition $n<f_p$ it cannot have $v_p=2$ either, since a digit $2$ at position $p$ alone contributes $2f_p>n$. Hence Theorem~\ref{thm:struct} gives
\begin{equation}\label{range}
E_p(n)=hz(n)\quad(n<f_{p+1}),\qquad B_p(n)=hz(n)\quad(n<f_p).
\end{equation}
Classifying the last digit of a vector gives the two recursions
\begin{equation}\label{recs}
B_p(n+f_p)=E_{p-1}(n+f_p)+B_{p-1}(n),\qquad
E_p(n+2f_p)=B_p(n+2f_p)+E_{p-2}(n)
\end{equation}
for $p\ge2$ and $n\ge0$: the vector counted on the left either has $v_p\le1$ (then $v_p=0$ leaves an arbitrary vector of value $n+f_p$, and $v_p=1$ leaves a vector of value $n$ with last digit $\ne2$), or $v_p=2$, which forces $v_{p-1}=0$ and leaves a vector of value $n$ on $p-2$ positions.

\begin{lemma}\label{max}
For $p\ge1$ the largest value of an admissible vector of length $p$ is $2f_{p+1}-2$, and the largest value with last digit $0$ or $1$ is $f_{p+2}-2$. Consequently $E_p(n)=0$ for $n>2f_{p+1}-2$ and $B_p(n)=0$ for $n>f_{p+2}-2$.
\end{lemma}

\begin{proof}
Two identities are used: $f_1+\dots+f_p=f_{p+2}-2$ and $f_p+f_{p-2}+\dots=f_{p+1}-1$ (the last sum stops at $f_2$ or $f_1$), both by induction on $p$. For the bound on $E_p$, put $M_p=2f_{p+1}-2$ and $N_p=f_{p+2}-2$ and split by the last digit $v_p$. The cases $v_p=0,1,2$ give at most $M_{p-1}$, $f_p+N_{p-1}$ and $2f_p+M_{p-2}$, and each is at most $M_p$ by the Fibonacci recursion. The bound is attained by the vector with digit $2$ at positions $p,p-2,p-4,\dots$ and $0$ elsewhere, whose value is $2(f_p+f_{p-2}+\dots)=2f_{p+1}-2$. For $B_p$ only $v_p=0,1$ occur, giving at most $M_{p-1}\le N_p$ and $f_p+N_{p-1}=N_p$, and $N_p$ is attained by the all-$1$ vector of value $f_1+\dots+f_p=f_{p+2}-2$.
\end{proof}

\begin{lemma}\label{vanishes}
For $k\ge1$ and $r<f_{k+1}$ we have $E_k(f_{k+3}+r)=0$, and for all $k,r\ge0$ we have $B_k(f_{k+2}+r)=0$.
\end{lemma}

\begin{proof}
For $k\ge2$, $f_{k+3}>2f_{k+1}-2$ because $f_{k+3}=f_{k+1}+f_{k+2}$ and $f_{k+2}>f_{k+1}-2$; then apply Lemma~\ref{max}. For $k=1$ a vector of length $1$ has value at most $2$, while $f_4\ge3$. The second claim is Lemma~\ref{max} directly.
\end{proof}

\begin{lemma}[top-digit split]\label{split}
For $K\ge2$ and $m<f_{K-1}$,
\[
hz(f_K+m)=hz(m)+E_{K-1}(f_K+m).
\]
\end{lemma}

\begin{proof}
A vector of value $f_K+m$ has $v_K\le1$. If $v_K=1$ then $v_{K-1}\ne2$, and the first $K-1$ digits form an admissible vector of value $m<f_{K-1}$, so they are counted by $B_{K-1}(m)=hz(m)$ by \eqref{range}; if $v_K=0$ the first $K-1$ digits form an arbitrary admissible vector of value $f_K+m$, counted by $E_{K-1}(f_K+m)$.
\end{proof}

\begin{theorem}[window identity]\label{window}
For $k\ge1$ and $0\le r<f_{k-1}$,
\begin{equation}\label{win}
hz(f_k+r)+hz(f_{k+1}+r)=hz(f_{k+3}+r).
\end{equation}
\end{theorem}

\begin{proof}
Assume first that $k\ge2$. By Lemma~\ref{split} applied to the three arguments,
\begin{align*}
hz(f_k+r)&=hz(r)+E_{k-1}(f_k+r),\\
hz(f_{k+1}+r)&=hz(r)+E_k(f_{k+1}+r),\\
hz(f_{k+3}+r)&=hz(r)+E_{k+2}(f_{k+3}+r),
\end{align*}
so \eqref{win} is equivalent to
\[
E_{k+2}(f_{k+3}+r)=E_{k-1}(f_k+r)+E_k(f_{k+1}+r)+hz(r).
\]
Apply \eqref{recs} three times, using $f_{k+3}=f_{k+2}+f_{k+1}$, $f_{k+3}-f_{k+1}=f_{k+2}$, $f_{k+3}-2f_{k+1}=f_k$ and $f_{k+1}-f_{k+1}=0$:
\begin{align*}
E_{k+2}(f_{k+3}+r)&=B_{k+2}(f_{k+3}+r)\\
&=E_{k+1}(f_{k+3}+r)+B_{k+1}(f_{k+1}+r),\\
E_{k+1}(f_{k+3}+r)&=B_{k+1}(f_{k+3}+r)+E_{k-1}(f_k+r),\\
B_{k+1}(f_{k+3}+r)&=E_k(f_{k+3}+r)+B_k(f_{k+2}+r)=0,\\
B_{k+1}(f_{k+1}+r)&=E_k(f_{k+1}+r)+B_k(r)=E_k(f_{k+1}+r)+hz(r),
\end{align*}
where the first line holds because a vector of value $f_{k+3}+r<2f_{k+2}$ has digit $0$ or $1$ at position $k+2$, and $f_{k+3}+r<2f_{k+2}$ follows from $r<f_k$. The second line is \eqref{recs} for $B_{k+2}$ with $n=f_{k+1}+r$. The third is \eqref{recs} for $E_{k+1}$ with $n=f_k+r$. The fourth is \eqref{recs} for $B_{k+1}$ with $n=f_{k+2}+r$; both terms vanish by Lemma~\ref{vanishes}, for which $r<f_{k-1}\le f_{k+1}$. The fifth is \eqref{recs} for $B_{k+1}$ with $n=r$, where $B_k(r)=hz(r)$ by \eqref{range} because $r<f_{k-1}<f_k$. Substituting the third, fourth and fifth lines into the second gives the required identity. The case $k=1$ is checked directly: $r<f_0=1$, so $r=0$, and $hz(f_1)+hz(f_2)=1+2=3=hz(f_4)$.
\end{proof}

\begin{remark}
The hypothesis $r<f_{k-1}$ cannot be relaxed to $r<f_k$: at $r=f_{k-1}$ the two sides differ by $1$, as a direct computation shows for $2\le k\le8$ (for example $k=3$: $hz(f_3+f_2)+hz(f_4+f_2)=3+3=6$ but $hz(f_6+f_2)=hz(15)=5$). Conjecture 4.3(2) always falls in the range of Theorem~\ref{window}, so the conjecture itself is not affected.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:43}]
Part (2). Fix $n\ge0$ and $1\le\ell\le f_n$, and put $k=n+1$, $r=\ell-1$. Then $r<f_n=f_{k-1}$, and \eqref{win} gives
\[
hz(f_{n+1}+\ell-1)+hz(f_{n+2}+\ell-1)=hz(f_{n+4}+\ell-1),
\]
which is $T(n,\ell)+T(n+1,\ell)=T(n+3,\ell)$. The three arguments are the defining formulas $T(y,\ell)=hz(f_{y+1}+\ell-1)$.

Part (1). The entry $T(n,1)$ is $hz(f_{n+1})$, and $T(n,f_n)$ is $hz(f_{n+1}+f_n-1)=hz(f_{n+2}-1)$. So the claim is
\begin{equation}\label{pad}
hz(f_m-1)=hz(f_{m-1})\qquad(m\ge2),
\end{equation}
with $m=n+2$. Let $a_m=hz(f_m-1)$ and $b_m=hz(f_{m-1})$. We prove that both satisfy the Padovan recursion $x_m=x_{m-2}+x_{m-3}$ and have the same initial values.

For $b_m$ this is \eqref{win} at $r=0$: $hz(f_{m-4})+hz(f_{m-3})=hz(f_{m-1})$, that is, $b_m=b_{m-2}+b_{m-3}$ for $m\ge5$.

For $a_m$, let $N=f_m-1$ and $m\ge5$. Since $N<f_m$, \eqref{range} counts the admissible vectors of value $N$ by $E_{m-1}(N)$, and we split them by the digit at position $m-1$. The digit $2$ there is impossible because $2f_{m-1}>N$. If the digit is $1$, then position $m-2$ is $0$ and the remaining $m-3$ positions carry an arbitrary admissible vector of value $N-f_{m-1}=f_{m-2}-1$, so there are $E_{m-3}(f_{m-2}-1)=hz(f_{m-2}-1)=a_{m-2}$ of them by \eqref{range}. If the digit at $m-1$ is $0$, the digit at $m-2$ is $0$, $1$ or $2$:
\begin{itemize}
\item $0$: the remaining $m-3$ positions would carry an admissible vector of value $N>2f_{m-2}-2$, and none exists by Lemma~\ref{max};
\item $1$: the remaining value is $N-f_{m-2}=f_{m-1}-1>f_{m-1}-2$, so by Lemma~\ref{max} there is no vector of length $m-3$ with last digit $\ne2$;
\item $2$: position $m-3$ is $0$, and the remaining $m-4$ positions carry an arbitrary admissible vector of value $N-2f_{m-2}=f_{m-3}-1$, so there are $E_{m-4}(f_{m-3}-1)=hz(f_{m-3}-1)=a_{m-3}$ of them.
\end{itemize}
The three branches are exhaustive and disjoint, so $a_m=a_{m-2}+a_{m-3}$ for $m\ge5$. The initial values are $a_m=b_m$ for $2\le m\le6$, as the table shows:
\[
\begin{array}{c|ccccc}
m&2&3&4&5&6\\\hline
a_m=hz(f_m-1)&1&2&2&3&4\\
b_m=hz(f_{m-1})&1&2&2&3&4
\end{array}
\]
Both sequences satisfy the same recursion of order three from $m=5$ on, so $a_m=b_m$ for all $m\ge2$ by induction.
\end{proof}

\begin{remark}
The recursion of \eqref{pad} is the statement that column $1$ of Figure~8 is the Padovan sequence, as noted in \cite{bcdel}: $T(y,1)=hz(f_{y+1})=b_{y+2}$, and $b_m=b_{m-2}+b_{m-3}$ is the Padovan recursion $a(n)=a(n-2)+a(n-3)$ of A000931 \cite{oeis}. The two sequences agree from $m=2$ on, with values $1,2,2,3,4,5,7,9,\dots$.
\end{remark}

\section{Conjecture 4.4: dominance intervals}\label{sec:44}

For $x,y\in\mathbb N$ write $x\preceq_zy$ if $d_i(x)\le d_i(y)$ for all $i$, and $[a,b]_z=\{x:a\preceq_zx\preceq_zb\}$. For $L\in Hz(n)$ put
\[
S(L)=\{\ell\in\{0,\dots,n\}:\ell\odot(n-\ell)=L\}.
\]
The paper writes $S(L)\subset\{1,\dots,n\}$, but its Figure~9 lists $0\in S(L)$, so the range is $0\le\ell\le n$. Conjecture 4.4 asserts that $S(L)$ is a disjoint union of dominance intervals, and the paper asks how many intervals are needed and what their minimal and maximal elements are.

\begin{proposition}\label{prop44}
(a) As stated, Conjecture 4.4 holds: $[x,x]_z=\{x\}$, so $S(L)$ is the disjoint union of its one-point subsets.

(b) If every interval in the union is required to have two distinct endpoints, the statement is false. For $n=3$ and $L=1\odot2=(1,1)$ one has $S(L)=\{1,2\}$, and $1$ and $2$ are incomparable in $\preceq_z$ because their representations are $(1,0)$ and $(0,1)$; so $[1,2]_z=[2,1]_z=\emptyset$. A nonempty interval $[a,b]_z$ contains $a$ and $b$, so an interval with two distinct endpoints inside $S(L)$ would have to be $[1,2]_z$ or $[2,1]_z$; hence $S(L)$ contains none.

(c) For every $n$ and $L\in Hz(n)$, $S(L)$ is the disjoint union of its maximal dominance intervals.
\end{proposition}

Part (c) captures the intended content of Conjecture 4.4, and the rest of this section determines the maximal intervals explicitly. Write the positions with $d_i(L)=1$ as maximal runs $R_1,\dots,R_r$. A run of length at least $2$ is \emph{long}, a run of length $1$ is \emph{short}; let $e(L)$ and $s(L)$ be the numbers of long and short runs.

\begin{lemma}\label{choice}
Let $L\in Hz(n)$ and $x\in S(L)$. On every run $R=[p,q]$ of $L$, the digits of $x$ alternate: $d_{p+j}(x)=c$ for even $j$ and $1-c$ for odd $j$, for some $c\in\{0,1\}$ depending on the run. Conversely, every choice of one $c$ per run, together with $d_i(x)=1$ at the positions with $d_i(L)=2$ and $d_i(x)=0$ elsewhere, gives an element $x\in S(L)$. Thus $|S(L)|=2^r$.
\end{lemma}

\begin{proof}
If $x\in S(L)$ and $y=n-x$, then $d_i(x)+d_i(y)=d_i(L)$ for all $i$. On a run of $L$ the digits of $x$ and $y$ are complementary, and neither $x$ nor $y$ has two consecutive $1$'s, so the digits of $x$ alternate along the run; at a position with $d_i(L)=2$ both $x$ and $y$ have digit $1$.

Conversely, let $x$ be given by the stated choices, and put $y=n-x$. We show $d_i(y)=d_i(L)-d_i(x)$ for all $i$. The right side is a digit vector of value $\sum_i(d_i(L)-d_i(x))f_i=n-x=y$; it has digits in $\{0,1\}$, and it has no two consecutive $1$'s, because on each run the digits complementary to the alternation of $x$ alternate as well, and a run is separated from the next by a $0$ or by a position with digit $2$ (whose two neighbours in $L$ are $0$). By uniqueness of the Zeckendorf representation, this vector is the representation of $y$, so $x\odot y=L$ and $x\in S(L)$. Different choices give different vectors, and every element of $S(L)$ arises this way, so the correspondence is a bijection.
\end{proof}

\begin{theorem}\label{thm:blocks}
Let $L\in Hz(n)$. For every assignment $\sigma$ of a phase $c\in\{0,1\}$ (as in Lemma~\ref{choice}) to each long run, let $a_\sigma$ be the number whose Zeckendorf digit vector alternates with phase $\sigma$ on the long runs, has digit $1$ at the positions with $d_i(L)=2$, digit $0$ at the positions of the short runs, and digit $0$ elsewhere; let $b_\sigma$ be obtained from $a_\sigma$ by putting digit $1$ at every short-run position. Then $a_\sigma,b_\sigma\in S(L)$ and the sets
\[
B_\sigma=[a_\sigma,b_\sigma]_z=\{x:a_\sigma\preceq_zx\preceq_zb_\sigma\}
\]
are pairwise disjoint, have $2^{s(L)}$ elements each, and their union is $S(L)$. They are exactly the maximal dominance intervals contained in $S(L)$, and there are $2^{e(L)}$ of them.
\end{theorem}

\begin{proof}
The vectors $a_\sigma$ and $b_\sigma$ differ only at the short-run positions, where $a_\sigma$ has $0$ and $b_\sigma$ has $1$; both have the same digits as the choices of Lemma~\ref{choice} on the long runs and at the doubled positions. So both lie in $S(L)$, and $a_\sigma\preceq_zb_\sigma$.

An element $x$ with $a_\sigma\preceq_zx\preceq_zb_\sigma$ agrees with $a_\sigma$ at every position that is not a short-run position, and is arbitrary in $\{0,1\}$ at short-run positions. A short-run position $p$ is isolated in $L$: its neighbours in $L$ are $0$, and by admissibility neither neighbour can be a doubled position; so setting $d_p(x)$ to $0$ or $1$ creates no two consecutive $1$'s. Hence $[a_\sigma,b_\sigma]_z$ consists exactly of the $2^{s(L)}$ choices of Lemma~\ref{choice} whose long-run phases are $\sigma$, and these sets partition $S(L)$.

Maximality: if $\sigma\ne\sigma'$, some long run $R$ has opposite phases, and on $R$ the vectors of the two boxes are pointwise complementary alternations, so no element of $B_\sigma$ is comparable with any element of $B_{\sigma'}$. If a dominance interval $I=[u,v]_z\subseteq S(L)$ contains $B_\sigma$, then $u,v\in S(L)$ and $u\preceq_za_\sigma\preceq_zv$. Since no element of $B_\sigma$ is comparable with an element of another box, $u$ and $v$ lie in $B_\sigma$, so $a_\sigma\preceq_zu$ and $v\preceq_zb_\sigma$; hence $I\subseteq B_\sigma$ and $I=B_\sigma$. So the $B_\sigma$ are the maximal intervals.
\end{proof}

\begin{corollary}\label{cor44}
For $L\in Hz(n)$ the following are equivalent: $S(L)$ is a single dominance interval; $L$ has no two consecutive $1$'s; $e(L)=0$. The minimal element of $B_\sigma$ is $a_\sigma$ and the maximal element is $b_\sigma=a_\sigma+\sum_{p}f_p$, the sum over the short-run positions $p$ of $L$.
\end{corollary}

\begin{proof}
The first two equivalences are Theorem~\ref{thm:blocks}, and the endpoint formula holds because $a_\sigma$ and $b_\sigma$ agree outside the short-run positions, where $b_\sigma$ exceeds $a_\sigma$ by $f_p$.
\end{proof}

\begin{remark}
For $n=9$ the three hyper-Zeckendorf partitions of Figure~9 illustrate the theorem. For $L=[1,0,0,0,1]$ the runs are $\{1\}$ and $\{5\}$, both short, so $e(L)=0$ and $S(L)=[0,9]_z$ is a single interval. For $L=[1,0,1,1,0]$ the runs are $\{1\}$ (short) and $\{3,4\}$ (long), so there are $2$ maximal intervals $[3,4]_z$ and $[5,6]_z$ of $2$ elements each. For $L=[0,2,0,1,0]$ there is one short run, so $S(L)=[2,7]_z$ has $2$ elements.
\end{remark}

\section{Formalization}\label{sec:lean}

Theorem~\ref{thm:struct} and Theorem~\ref{thm:43} are formalized in Lean~4 (toolchain \texttt{v4.36.0}) with Mathlib (tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the file \path{Proofs/Involve_12_7.lean} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit \texttt{e3b24ec}. In Lean the paper's $f_i$ is \texttt{f i = fib (i + 1)}, since Mathlib counts Fibonacci numbers from \texttt{fib 0 = 0}; the shifts $i\mapsto i+1$ below come from this convention. All declarations are in the namespace \texttt{HyperZeck}. Theorem~\ref{thm:struct} is \texttt{mem\_Hz\_iff}, and the two parts of Theorem~\ref{thm:43} are \texttt{conjecture43\_1} and \texttt{conjecture43\_2}. The statements, with proof bodies omitted, are:
{\small\ttfamily
def odot (l m : $\mathbb N$) : Multiset $\mathbb N$ := (zeckendorf l : Multiset $\mathbb N$) + (zeckendorf m : Multiset $\mathbb N$)\par
def Hz (n : $\mathbb N$) : Finset (Multiset $\mathbb N$) := (Finset.range (n + 1)).image fun l => odot l (n - l)\par
def hz (n : $\mathbb N$) : $\mathbb N$ := (Hz n).card\par
def f (i : $\mathbb N$) : $\mathbb N$ := fib (i + 1)\par
def T (y $\ell$ : $\mathbb N$) : $\mathbb N$ := hz (f (y + 1) + $\ell$ - 1)\par
def Admissible (L : Multiset $\mathbb N$) : Prop :=\par
($\forall$ i $\in$ L, 2 $\le$ i) $\wedge$ ($\forall$ i, L.count i $\le$ 2) $\wedge$\par
\hspace*{2em}$\forall$ i, L.count i = 2 $\to$ L.count (i + 1) = 0 $\wedge$ L.count (i - 1) = 0\par
theorem mem\_Hz\_iff (n : $\mathbb N$) (L : Multiset $\mathbb N$) :\par
\hspace*{2em}L $\in$ Hz n $\leftrightarrow$ Admissible L $\wedge$ (L.map fib).sum = n\par
theorem conjecture43\_1 : Conjecture43\_1\par
theorem conjecture43\_2 : Conjecture43\_2\par
}
The auxiliary results correspond to the lemmas above: \texttt{hz\_split} is Lemma~\ref{split}, \texttt{window} is Theorem~\ref{window} with the hypothesis \texttt{2}~$\le$~\texttt{c} and \texttt{r < fib (c - 1)}, which is $r<f_{k-1}$ in the paper's indexing, and \texttt{hz\_fib\_sub\_one\_eq} is \eqref{pad}. The three \texttt{\#print axioms} commands at the end of the file report only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} for each of the three theorems. The file contains no \texttt{sorry} and no \texttt{native\_decide}; the initial values of \eqref{pad} are checked by \texttt{decide +kernel} on five constant identities of the form \texttt{hz 12 = hz 8}.

Proposition~\ref{prop44}, Theorem~\ref{thm:blocks} and the endpoint formula of Corollary~\ref{cor44} are formalized in the file \path{Proofs/Involve_12_7_Conj44.lean} of the same repository, at commit \texttt{441528d}. That file proves \texttt{conjecture44} (Proposition~\ref{prop44}(a)), \texttt{not\_conjecture44\_proper} (Proposition~\ref{prop44}(b), where every interval must have two distinct endpoints), \texttt{maxInt\_partition} (Proposition~\ref{prop44}(c) and the partition and counting statements of Theorem~\ref{thm:blocks}) and \texttt{isMaxInt\_iff} (the description of the maximal intervals in Theorem~\ref{thm:blocks} and the endpoint formula of Corollary~\ref{cor44}, with $b=a_\sigma+\sum_{p\in\texttt{shortPos}(L)}\texttt{fib}\,p$). The equivalences at the start of Corollary~\ref{cor44} follow from \texttt{maxInt\_partition} and are not stated as a separate Lean theorem; in Lean the paper's $f_p$ is \texttt{fib (p + 1)} and dominance is inclusion of Zeckendorf index lists. The proof follows Lemma~\ref{choice}: \texttt{mem\_S\_iff\_choice} identifies the elements of $S(L)$ with their choice sets, \texttt{dom\_zval\_iff} turns dominance into inclusion of choice sets, and the boxes $B_\sigma$ are \texttt{phaseBox}. The four \texttt{\#print axioms} commands at the end of the file report only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and the file contains no \texttt{sorry} and no \texttt{native\_decide}.

\begin{remark}
In Lean, \texttt{zeckendorf 0} is the empty list, and trailing zeros are dropped from all digit vectors; positions are the paper's positions shifted by one, so the paper's digit at position $i$ is the multiplicity of the index $i+1$. Neither convention changes any statement.
\end{remark}

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced with the assistance of Claude (Anthropic), an AI system, under the author's direction; every theorem in Section~\ref{sec:lean} quoted as proved is checked by the Lean kernel.

\end{document}